\documentclass[11pt,twoside]{article}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1.02in,headheight=15pt,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,61,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The minimal spanning forest on the cubic lattice is connected},
  pdfauthor={Tianyi Bai and Yuval Peres},
  pdfsubject={Invasion percolation and minimal spanning forests on the cubic lattice},
  pdfkeywords={minimal spanning forest, invasion percolation, critical percolation}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\con}{\leftrightarrow}
\newcommand{\lab}{\mathcal F}
\newcommand{\hist}{\mathcal H}
\newcommand{\ind}{\mathbf{1}}

\allowdisplaybreaks[1]
\title{\bfseries The minimal spanning forest on \(\Z^3\) is connected}
\author{Tianyi Bai\textsuperscript{1} \and Yuval Peres\textsuperscript{2}}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
 \begin{center}
 {\LARGE\@title\par}\vskip 1.2em
 {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}\vskip .8em
 \begin{minipage}{0.92\textwidth}\centering\footnotesize
 \textsuperscript{1}State Key Laboratory of Mathematical Sciences,
 Academy of Mathematics and Systems Science,\\
 Chinese Academy of Sciences, Beijing, China.
 \href{mailto:tianyi.bai73@amss.ac.cn}{\nolinkurl{tianyi.bai73@amss.ac.cn}}\\[3pt]
 \textsuperscript{2}Beijing Institute of Mathematical Sciences and
 Applications, Beijing, China.
 \href{mailto:yperes@gmail.com}{\nolinkurl{yperes@gmail.com}}
 \end{minipage}\par
 \end{center}\vskip .6em}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We prove that the minimal spanning forest on the nearest-neighbour
cubic lattice is almost surely a single tree. More precisely, start two
invasions at distance $r$ in the same edge environment and stop each
on exiting a box of radius $R$ centred at the first seed. The probability
that their traces are disjoint is at most $C(r/R)^\epsilon$ for some
$\epsilon>0$. The proof explores critical clusters in the order in
which an invasion enters them. We control the effect of removing the
clusters already explored by measuring the loss of connection
probabilities near a randomly chosen sphere. The percolation inputs
are the three-dimensional estimates of Guo, Li and Zeng and the path
comparison of Feng.
\end{abstract}

\section{Introduction}\label{intro}

Assign independent uniform $[0,1]$ labels to the nearest-neighbour
edges of $\Z^3$. In a finite connected graph the minimum spanning tree
can be constructed from any starting vertex by repeatedly adding the
least-labelled edge leaving the current tree. On an infinite graph
this procedure, called \emph{invasion percolation}, can leave vertices
unvisited forever. We show that on $\Z^3$ the trees grown from any two
vertices in the same environment intersect almost surely.

Write $|z|=\|z\|_\infty$, $B_R(x)=\{z:|z-x|\le R\}$ and
$S_R(x)=\{z:|z-x|=R\}$. We omit the centre when it is zero. For
$v\in B_R(x)$, let $I_R^x(v)$ be the set of vertices visited by the
invasion from $v$ strictly before its first step outside $B_R(x)$.
This includes $v$. Both invasions use the same labels and each has
its own stopping time.

\begin{theorem}\label{main}
There are constants $\epsilon>0$ and $C<\infty$ such that for all
distinct $x,y\in\Z^3$ and integers $R\ge |x-y|$,
\begin{equation}\label{tail}
 \PP\big(I_R^x(x)\cap I_R^x(y)=\varnothing\big)
       \le C\left(\frac{|x-y|}{R}\right)^\epsilon .
\end{equation}
\end{theorem}

Recall the edge descriptions of the minimal spanning forests
\cite{lps}. The free forest omits an edge if its endpoints can be
joined by a path of strictly lighter edges. The wired forest also
omits it if both endpoints have paths to infinity using strictly
lighter edges. These definitions apply almost surely since all
labels are distinct. They depend only on the ordering of the labels,
as does the invasion process. The results therefore hold for any
common continuous real label law; for a general such
law, replace the threshold $p_c$ below by a number $t$ with
$\PP(\text{label}<t)=p_c$.

\begin{corollary}\label{forest}
Almost surely the wired and free minimal spanning forests on $\Z^3$
coincide and form a single tree. For its path $\Gamma(x,y)$ between
$x$ and $y$,
\[
   \PP\big(\Gamma(x,y)\not\subseteq B_R(x)\big)
        \le C\left(\frac{|x-y|}{R}\right)^\epsilon
        \qquad (R\ge |x-y|>0).
\]
\end{corollary}
\begin{proof}
An invasion edge has the smallest label among all edges leaving a
finite vertex set. No lighter path can join its endpoints or lead
from the inside endpoint to infinity, since it would have to cross
the same cut. Every invasion edge thus belongs to the wired forest.
Letting $R\to\infty$ in \eqref{tail} and using countability gives
connectivity simultaneously for all pairs. The free forest contains
the wired forest and is acyclic, so the forests coincide. Whenever
the two stopped invasions meet, their union contains a connecting
path inside the box, proving the bound.
\end{proof}

\subsection{History and related work}\label{history}

\paragraph{The connectivity question.}
Newman and Stein \cite{ns94,ns} related the number of trees in the
minimal spanning forest of $\Z^d$ to the number of ground states of a
highly disordered spin glass. The resulting question, recorded by
Lyons, Peres and Schramm \cite[Question~6.8]{lps}, asks for which
dimensions the forest on $\Z^d$ is almost surely a single tree.
Corollary~\ref{forest} answers it in dimension three. The answer is
also known for $d=2$, where the forest is connected, and for $d\ge7$,
where it is not. We discuss both cases below. To our knowledge the
question remains open in dimensions $4$, $5$ and $6$. For comparison,
Pemantle \cite{pemantle} proved that the uniform spanning forest on
$\Z^d$ is a single tree exactly when $d\le4$.

\paragraph{The role of dimension.}
Write $I(v)$ for the full invasion from $v$, and put
\[
 g(x)=\PP(x\in I(0)),\qquad
 \tau_F(x)=\PP\big(I(0)\cap I(x)\ne\varnothing\big).
\]
The second quantity is the probability that $0$ and $x$ lie in the same
tree. Newman and Stein \cite[Sections~4--5]{ns} proved that
$\sum_x g(x)^2<\infty$ implies the existence of infinitely many disjoint
invasions. This sum is the expected size of the intersection of two
independent copies of $I(0)$. Comparing with independent sets of fractal
dimension four, they suggested $8$ as the critical dimension. This
agrees with the prediction $g(x)\asymp|x|^{4-d}$ in high dimensions,
for which van der Hofstad and J\'arai \cite{hj} gave a heuristic, since
the sum would then converge exactly when $d>8$. In the forest, however,
the two invasions use the same labels. By studying the edge through
which one invasion first meets the other, Jackson and Read
\cite[Section~II.E]{jr} predicted the critical dimension $6$, and a
volume exponent of $6$ for the trees above it, in agreement with their
calculation on the Bethe lattice. Below that dimension they considered
a single tree plausible.

\paragraph{High dimensions.}
Bai, Gu and Peres \cite[Theorem~1.1]{bgp} proved that for every $d\ge7$
the minimal spanning forest on $\Z^d$ has infinitely many components
almost surely, and that
\[
  g(x)\asymp(1+|x|)^{4-d},\qquad
  \tau_F(x)\asymp(1+|x|)^{6-d}.
\]
In particular, in dimensions seven and eight the forest is disconnected
even though $\sum_x g(x)^2$ diverges. Their Theorem~1.2 gives the same
conclusions on finite-range lattices in $d>6$ whenever the critical
percolation two-point function is of order $|x|^{2-d}$. Hara and Slade
\cite{hs} introduced the lace expansion for percolation and verified the
triangle condition in high dimensions. Hara, van der Hofstad and Slade
\cite{hhs} then obtained the two-point estimate for sufficiently
spread-out models with $d>6$, and Duminil-Copin and Panis \cite{dcp}
gave a new proof. For the nearest-neighbour lattice the estimate is due
to Fitzner and van der Hofstad \cite{fh} for $d\ge11$ and to Bai and
Peres \cite{tp} for $d\ge7$.

\paragraph{Meeting through a critical cluster.}
For their upper bound on $\tau_F$, Bai, Gu and Peres condition on the
first invasion and estimate where the second one first meets it. The
converse direction is closer to our setting. In the words of
\cite[Abstract]{bgp}, ``For the lower bound, we study the probability
that both invasions enter a common critical cluster.'' They stop each
of two local invasions just after it exhausts a critical cluster, and
estimate the probability that both then enter the same cluster outside
the explored regions \cite[Section~9]{bgp}. Here we stop the first
exploration \emph{during} a critical cluster and ask the second invasion
to hit that cluster. No explicit two-point estimate is known in
dimension three. Instead, the estimates of Guo, Li and Zeng
\cite{glz,lb}, together with Feng's path comparison \cite{feng}, allow
us to repeat this construction on a sequence of scales with a uniform
conditional probability of success.

\paragraph{The plane and slabs.}
Chayes, Chayes and Newman \cite[Appendix, Theorem~A.1]{ccn} proved that
on $\Z^2$ invasion clusters from different seeds have finite symmetric
difference almost surely. Alexander
\cite[Proposition~2.1 and Theorem~4.2]{alex} described the bonds of the
forest through invasion and showed that two vertices lie in the same
tree exactly when their invasion clusters have finite symmetric
difference. He also gave a proof of connectivity by planar duality
\cite[Theorems~2.5--2.6 and Example~2.7]{alex}. Alexander and Molchanov
\cite{am} proved that the forest on the square lattice is a single
one-ended tree. Newman, Tassion and Wu \cite{ntw} established
connectivity on slabs $\Z^2\times\{0,\dots,k\}^{d-2}$ of fixed thickness,
extending the gluing method with which Duminil-Copin, Sidoravicius and
Tassion \cite{dst} had excluded an infinite critical cluster on slabs.
Passing from slabs to $\Z^3$ poses a difficulty. A path joining two
vertices in a slab forest can lose edges when the slab is enlarged,
since new paths of lighter edges become available. Our estimate
\eqref{tail} concerns invasions in the full lattice.

Scaling limits of planar minimal spanning trees were studied by
Aizenman, Burchard, Newman and Wilson \cite{abnw}, and Garban, Pete and
Schramm \cite{gps} proved that the limit exists and is unique for a
version of the triangular lattice.

\paragraph{Invasion percolation.}
Chayes, Chayes and Newman \cite{ccn} related the geometry of the
invaded region to critical and supercritical Bernoulli percolation.
J\'arai \cite{jarai} compared planar invasion with the incipient
infinite cluster, and Bock and Damron \cite{bd} studied the probability
of accepting edges with labels near $p_c$ in the plane. On regular
trees, Angel, Goodman, den Hollander and Slade \cite{aghs} obtained
scaling limits for the multipoint functions and the volume of the
invasion cluster.

\paragraph{Critical percolation in three dimensions.}
Our proof depends on recent progress on critical percolation on
$\Z^3$. Kozma and Nitzan \cite{kn} reduced the absence of an infinite
critical cluster to a connection inequality on finite graphs. This
inequality has since been proved, see Blanc-Renaudie \cite{br}, and Wu
and Yang \cite{wy} gave another proof that there is no infinite critical
cluster for $d\ge3$. Feng \cite{feng} proved that the one-arm
probability $\pi(n)$ decays polynomially for every $d\ge3$. In the other
direction, Guo, Li and Zeng \cite{glzlow} showed that $n\pi(n)\to\infty$
when $d=3$, and later improved this to $\pi(n)\ge cn^{-1+\epsilon_0}$
for some $\epsilon_0>0$ \cite[Theorem~0.1]{lb}. Their paper \cite{glz}
derives quasi-multiplicativity and the relation between the two-point
function and $\pi(n)^2$ from a uniform annulus version of that bound
\cite[Theorem~0.2]{lb}. The estimates that we use are stated in
Section~\ref{setup}.

\subsection{Idea of the proof}

Call an edge open if its label is less than the critical bond
probability $p_c$. Each invasion exhausts the open cluster it enters
before moving on to the next one. Our aim is to make the second
invasion enter a cluster visited by the first. There is a difficulty
even in finding a large cluster for the first invasion. The choice of
each new starting point depends on the search so far, and every
unsuccessful exploration removes possible routes to the target.

We first formulate a search estimate that applies uniformly to these
adaptive choices. Section~\ref{couple} uses it twice. We pause the
first invasion when its current cluster has a substantial conditional
probability of reaching a distant sphere. We then use the explored
part of this cluster as the target for the second search. This gives
a probability of meeting bounded away from zero even after fixing
all labels in an inner box.

Sections~\ref{local} and~\ref{estimates} prove the search estimate.
The main device is to choose an intermediate radius independently
of the search. Averaging over this radius limits the total probability
of success assigned to trials that begin close to the corresponding
sphere. The same probabilities bound how much those trials can
decrease the chance of reaching the target from points on the sphere.
This connection between success and loss is the content of
Lemma~\ref{loss}.

\section{Critical percolation and the search estimate}\label{setup}

\subsection{Percolation estimates}

We write $E\con F$ when there is an open path from a vertex of $E$
to one of $F$, allowing paths of length zero. For a singleton we
write its vertex. In critical bond percolation on $\Z^3$ let
\[
  \pi(r)=\PP(0\con S_r),\qquad W(r,R)=\PP(B_r\con S_R).
\]
A vertex has an \emph{arm of radius $r$} if it is joined by an
open path to the sphere of radius $r$ about it. All radii of
lattice spheres are integers and $\pi(0)=1$.
Constants $c,C>0$ may change from line to line, and $f\asymp g$
means $cg\le f\le Cg$ uniformly in the displayed parameters.

By Guo, Li and Zeng \cite[Theorem 1.1, (1.1) and (1.3)]{glz},
there are some constants $0<\kappa\le a<1$ and a fixed
integer $K_0$ (rounded up if necessary), such that the following bounds
hold at positive integer scales:
\begin{align}
 c(r/R)^a&\le \pi(R)/\pi(r)\asymp W(r,R)\le C(r/R)^\kappa,
                    &&1\le r\le R, \label{ratio}\\
 \PP(0\con z\text{ in }B_{K_0r})&\ge c\pi(r)^2,
                    && r\le |z|\le 2r .\label{conf}
\end{align}
The proof of \eqref{ratio} in \cite{glz} uses the uniform annulus estimate of
the same authors \cite[Theorem 0.2]{lb}. Two consequences will be
used repeatedly. First, $\pi(R)\to0$, so all critical clusters are
finite almost surely. Second,
\begin{equation}\label{sum}
 \sum_{i=0}^d\pi(i)\le C d\pi(d)\qquad(d\ge1).
\end{equation}
Indeed $\pi(i)\le C(d/i)^a\pi(d)$ for $1\le i\le d$ and
$\sum_{i=1}^d i^{-a}\le C d^{1-a}$. The term at zero is absorbed
since $d\pi(d)\ge c d^{1-a}$.

We use two inequalities on finite graphs with independent edges,
allowing individual opening probabilities in $[0,1]$. For increasing
events $E,F$, let $E\mathbin{\square} F$ denote the event that disjoint
sets of open edges witness $E$ and $F$. The van den Berg--Kesten
inequality (BK) \cite{bk} gives
$\PP(E\mathbin{\square} F)\le\PP(E)\PP(F)$.
The second inequality is Feng's path comparison
\cite[Theorem 2]{feng}. In the form we need it reads
\begin{equation}\label{feng}
 \PP(o\con T\mid o\con D)\ge
 \tfrac13\min_{\gamma:o\to D}\PP(\gamma\con T)
\end{equation}
for $o\notin D$ with $\PP(o\con D)>0$. The minimum is over all
deterministic simple paths from $o$ to their first vertex in $D$.
On the right one tests connectivity from the vertex set of $\gamma$
in an independent configuration, without requiring the path to be
open. The inequality follows from the bound on the conditional
probability of a miss in \cite{feng} and $1-(1-t)^{1/3}\ge t/3$.
To use a set as the source, add a vertex joined to each of its
members by an always-open edge. Hitting this new vertex is equivalent
to hitting the set. Deleting the new source in the
fresh sample can only decrease the path's hit probability, so the
lower bound used below still holds.

\subsection{An adaptive search}\label{algorithm}

Let $G$ be a finite subgraph of the lattice with an additional set
$A$ of target vertices. Each target is a leaf attached by a single
edge to a lattice vertex. Give the edges independent labels, with the
state of each edge determined by its own label. Deterministic labels
are allowed. For $q\in\{4,16\}$ and a positive integer $n$, set
\[
  D_q=\{v:(q-1)n\le |v|\le(q+2)n\}.
\]
Assume that $G$ contains $D_q$ and all its incident lattice edges,
that these edges are critical, and that no target is attached in
$D_q$. We require
\begin{equation}\label{initial}
     \PP(A\con S_{(q+1)n})\ge b
\end{equation}
for some fixed $b>0$. Only lattice vertices are assigned radii.

The search is a sequence of trials. Initially no lattice vertices
are discovered. Let $k_i$ be the maximum of $n$ and the radii of
all lattice vertices discovered before trial $i$.
\begin{enumerate}
\item Choose an undiscovered seed $o_i$ with $|o_i|\le k_i+1$.
Discover the seed and explore its open cluster in the graph remaining
after the preceding trials.
\item At each test reveal the label of one previously untested edge
from a vertex discovered in this trial to an undiscovered vertex or
a target. On an open test discover the other endpoint immediately.
A target hit ends the search successfully. Otherwise complete the
exploration of the cluster and delete its vertices.
\item The first trial to reach $S_{(q+1)n}$ is run to completion
unless a target is hit. If it finishes without a hit, the search
fails. The rule may declare success earlier between trials, for
example when it exhausts its component in the underlying lattice
graph. If there is no admissible seed before reaching the sphere,
the search stops with such a success.
\end{enumerate}
Choices use only the graph, the prescribed edge laws, past
observations and independent randomization. In particular the
rule has no access to the random labels between undiscovered
vertices. Each failed trial is deleted only after all edges
from its cluster to the remaining vertices and targets have
been tested.

\begin{proposition}[Uniform search estimate]\label{search}
There is an integer $K\ge100$ such that for all sufficiently large
$n=1000K^J$, $J$ a positive integer, every search satisfying the
above conditions succeeds with probability at least $\delta(b)>0$.
The bound is uniform in the graph, the search rule and the choice
of $q$.
\end{proposition}

The two values of $q$ place the searches in disjoint annuli.
Restricting $n$ to the indicated sequence makes every intermediate
radius in the proof integral. The ratio of successive scales is fixed,
which suffices for the polynomial bound in Theorem~\ref{main}.

\section{From the search estimate to intersecting invasions}\label{couple}

We deduce Theorem~\ref{main} from Proposition~\ref{search}.
By translation take $x=0$, and let $\lab_m$ be the $\sigma$-field
generated by labels of edges with both endpoints in $B_m$.

\subsection{Exploring clusters in invasion order}

Suppose an invasion has just entered an open cluster. Until it has
visited every vertex of that cluster, some open edge leaves the
visited set. No open edge leads out of any previously exhausted
cluster. Thus the invasion visits the entire new cluster before
taking another edge of label above $p_c$. This takes finitely many
steps almost surely by \eqref{ratio}. The next entry edge has the
smallest label on the boundary of the union of the completed clusters.

We may therefore explore a cluster in any order, revealing the
labels of tested edges and recording the boundary labels. At the
end of a trial these labels determine the next invasion seed.
The seed is adjacent to the visited set, so it satisfies the radius
constraint of Section~\ref{algorithm}. The order of individual
discoveries within a trial can differ from the invasion order.
Every vertex discovered in a partial trial will nevertheless be
visited by the invasion once it has entered that cluster.

\begin{lemma}\label{meet}
There are an integer $L>40$ and a constant $\delta>0$ such that,
for all sufficiently large $n=1000K^J$ and all $y\in B_{n/10}$,
\begin{equation}\label{cond}
 \PP\big(I^0_{Ln}(0)\cap I^0_{Ln}(y)\ne\varnothing
                       \mid\lab_{n/10}\big)\ge\delta
                       \quad\text{almost surely}.
\end{equation}
\end{lemma}
\begin{proof}
Condition on $\lab_{n/10}$. We regard the given labels as
deterministic. All remaining labels are still independent. All
assertions about these conditional laws hold almost surely.

\paragraph{Pausing the first invasion.}
Work in $B_{40n}$ with $q=4$. At each vertex of $S_{40n}$ attach
a target leaf by an always-open edge and test that edge on arrival.
The probability in \eqref{initial} is $W(5n,40n)\ge c$ by
\eqref{ratio}. Indeed a crossing can be restricted to the annulus
between the two spheres by taking its last visit to $B_{5n}$
before first hitting $S_{40n}$. Its existence is independent of
$\lab_{n/10}$.

Start the search at zero, choosing successive clusters in invasion
order. The underlying box is connected, so the search cannot run out
of seeds before hitting $S_{5n}$. By Proposition~\ref{search}, with
probability at least $\delta_0>0$ the first trial to reach $S_{5n}$
also reaches $S_{40n}$.

Pause this search at the first discovery on $S_{5n}$. Let $\hist$
be the $\sigma$-field generated by $\lab_{n/10}$ and
the observations up to this instant, and write
$V\subseteq B_{5n}$ for all vertices discovered so far and $C\subseteq V$
for those in the current trial. Define
\[
 b_1=\PP(\text{the current trial reaches }S_{40n}\mid\hist).
\]
Since $0\le b_1\le1$ and $\EE[b_1\mid\lab_{n/10}]\ge\delta_0$,
\begin{equation}\label{prom}
       \PP(b_1\ge\delta_0/2\mid\lab_{n/10})\ge\delta_0/2 .
\end{equation}
We decide whether $b_1\ge\delta_0/2$ from the history alone,
leaving the continuation unexplored.

\paragraph{Turning the unfinished cluster into a target.}
Remove the artificial outer leaves and delete $V$ from $B_{40n}$.
For each edge from a remaining vertex into $C$, keep its endpoint
outside $V$ and replace its endpoint in $C$ by a separate target
leaf. Call this collection of leaves $A$. Keep the original label of
each such edge, including all values already known. Given $\hist$ the
random labels still to be revealed have product law. Every tested
edge from $V$ to its complement is closed, because an open test
would have discovered the other endpoint.

In this graph,
\begin{equation}\label{identity}
               \PP(A\con S_{40n}\mid\hist)=b_1 .
\end{equation}
To see this, take the last exit from $C$ along an open continuation
of the unfinished trial. No completed cluster has an open exit, so
the rest of the path avoids $V$. Conversely, restoring the first
edge of a path from a target leaf to $S_{40n}$ gives a continuation
of the current cluster. This proves \eqref{identity} for the
conditional law, without any resampling of the original labels.

\paragraph{The second invasion.}
On $\{b_1\ge\delta_0/2\}$ the graph satisfies \eqref{initial} with
$q=16$ and $b=\delta_0/2$. Indeed every leaf path to $S_{40n}$
starts on the lattice at radius at most $5n+1$ and crosses $S_{17n}$.
The annulus $D_{16}$ is untouched. If $y\in V$, the
first invasion will visit $y$ by critical exhaustion. Otherwise
start the second search at $y$ in the graph just constructed.
Use only lattice edges when choosing the least-labelled edge for a
new trial. Test the target edges during cluster exploration. Declare
success on hitting $A$, or on exhausting the underlying lattice
component before reaching $S_{17n}$. In all other cases complete
the first trial reaching $S_{17n}$. The conditional probability of
success is at least $\delta_1>0$ by Proposition~\ref{search}.

We check the coupling with the full invasions. All clusters completed
by the first search before its pause lie strictly inside $B_{5n}$,
and the first invasion eventually visits all of $V$. In the second
search every trial completed before a successful trial or an early
exhaustion lies strictly inside $B_{17n}$. In particular the outer
boundary at radius $40n$ cannot affect the entry edges to those
trials or the next one.

Restore $V$ and compare successive entries of the second invasion.
As long as its clusters avoid $V$, restoring $V$ can first change
a choice of entry edge only by choosing an edge into $V$. If a
cluster entered at an unchanged seed gains an open path to $V$,
exhausting that cluster also gives a meeting. Otherwise its vertex set
is unchanged and the comparison continues. Hence, unless a meeting
has already occurred, a hit of $A$ gives an open connection from the
successful seed to $C$ in the original field. In the exhaustion case
the next edge leaving the finite visited set in the full lattice
must enter $V$. Each kind of success therefore gives an intersection.

\paragraph{Controlling the exit radius.}
By \eqref{prom}, conditionally on $\lab_{n/10}$ the event just
constructed has probability at least $p_*=\delta_0\delta_1/2$, counting
$y\in V$ as immediate success. Every critical cluster needed to obtain
the intersection meets $B_{17n}$. In particular, the seed of the
first trial reaching $S_{17n}$ has radius at most $17n$.
If $B_{17n}\not\con S_{Ln}$, all these clusters lie inside $B_{Ln}$.
Returning to the conditioning on $\lab_{n/10}$ alone gives
\[
 \PP(B_{17n}\con S_{Ln}\mid\lab_{n/10})
       = W(17n,Ln)\le C(17/L)^\kappa
\]
by the same annulus observation and \eqref{ratio}. Choose $L>40$
so that the right side is at most $p_*/2$. Subtracting this bound
from $p_*$ proves \eqref{cond} with $\delta=p_*/2$. This subtraction
requires no independence between the meeting and the crossing.
\end{proof}

\subsection{Iteration over scales}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $n_0$ to be the smallest scale allowed by Lemma~\ref{meet}
with $n_0\ge10|y|$. Thus $n_0\le C|y|$ for $y\ne0$.
Decrease $\delta$ if necessary so that $0<\delta<1$.
Fix a power $D$ of $K$ with $D\ge20L$ and put $n_i=n_0D^i$.
Let $F_i$ be the event that the invasions stopped separately on
exiting $B_{Ln_i}$ have disjoint traces. It is measurable with
respect to $\lab_{Ln_i+1}$, since only labels incident to $B_{Ln_i}$
can be examined up to the two exits. As $F_{i+1}\subseteq F_i$
and $Ln_i+1\le n_{i+1}/10$, we obtain
\[
 \PP(F_{i+1})=\EE\big[\ind_{F_i}\PP(F_{i+1}\mid\lab_{n_{i+1}/10})\big]
             \le(1-\delta)\PP(F_i).
\]
With $\PP(F_0)\le1-\delta$ this gives $\PP(F_i)\le(1-\delta)^{i+1}$.
For $R\ge Ln_0$ choose $i$ so that $Ln_i\le R<Ln_{i+1}$.
Then $(1-\delta)^{i+1}\le (Ln_0/R)^\epsilon$, where
$\epsilon=-\log(1-\delta)/\log D$. This proves \eqref{tail} after
enlarging the constant for $R<Ln_0$.
\end{proof}

\section{Local estimates for the target probability}\label{local}

We turn to the proof of Proposition~\ref{search}. We first compare the
probabilities of hitting the target from nearby points, uniformly
over the configuration of the graph far from those points.
Throughout this section we work in a finite independent
bond model on the whole graph, allowing deterministic edges.
A ball is \emph{intact} if it contains the ordinary lattice with
independent critical edges, with no extra edges incident to its
interior. In a residual graph obtained by deletions we will also use
arms confined to a ball with vertices missing. If the remaining edges
there are critical and there are no shortcuts, their arm probabilities
are bounded above by the full-lattice probabilities.

\begin{lemma}[Hitting from a list]\label{list}
Let $d\ge1$ be an integer. Let $v_1,\ldots,v_l$ have distinct values of one coordinate,
with their range in that coordinate at most $d$. Suppose a target
$T$ is outside every $B_{\lfloor d/3\rfloor}(v_i)$ and, up to that
radius, each local graph is a subgraph of the critical lattice,
with no extra edges incident to the interior of the
corresponding ball.
Set $h(v)=\PP(v\con T)$. Then
\[
 \PP(\{v_1,\ldots,v_l\}\con T)
       \ \ge\ \frac{\sum_i h(v_i)}{C d\pi(d)} .
\]
\end{lemma}
\begin{proof}
Let $N$ count the sites hitting $T$. For two distinct sites with
coordinate gap $k$, simultaneous hits supply an open connection
from one to $T$ edge-disjoint from an arm of radius $\lfloor k/3\rfloor$
from the other. For different clusters this is immediate. In one
cluster, take a tree joining the sites to one target vertex. The
balls of radius $\lfloor k/3\rfloor$ are disjoint. Thus at least one
branch from a site reaches its ball boundary by the time it meets
the other branch, leaving the other connection intact.
By BK the joint probability is at most
$(h(v_i)+h(v_j))\pi(\lfloor k/3\rfloor)$. There are at most two
partners at each gap. Thus, by \eqref{sum},
\[
 \EE N^2\le C\EE N\sum_{k=0}^d\pi(\lfloor k/3\rfloor)
          \le C d\pi(d)\EE N.
\]
The claim follows from $(\EE N)^2\le\PP(N>0)\EE N^2$.
\end{proof}

\begin{lemma}[Local comparison]\label{harnack}
There exist an integer $M\ge 10$ and $\eta\in(0,1)$ such that
whenever $B_{Ms}(z)$ is intact and disjoint from $A$, $s\ge1$ an
integer, for $h(y)=\PP(y\con A)$ and $Q=\PP(A\con B_{3s}(z))$,
\begin{equation}\label{har}
 h(z)\le \pi(s)Q,\qquad
 \inf_{y\in B_s(z)}h(y)\ge \eta\pi(s)Q\ge\eta h(z).
\end{equation}
\end{lemma}
\begin{proof}
The first bound follows by independence of the arm to $S_s(z)$
and the event of reaching $B_{3s}(z)$ from $A$, stopped on first
entry. For the second, apply \eqref{feng} from the source $A$ to
$B_{3s}(z)$ with target $\{y\}$. If $Q=0$ there is nothing to show.
On any candidate path take the segment from the last visit to
$S_{4s}(z)$ to the first hit of $B_{3s}(z)$. It has at least $s$
sites with consecutive distinct values of one coordinate. Indeed,
take a signed coordinate equal to $4s$ at the last visit above.
It drops to at most $3s$ on entry. The selected sites are
at distances between $2s$ and $5s$ from $y$. Choose $M> 6K_0+10$.
By \eqref{conf} at the individual distances and \eqref{ratio}, each
connects to $y$ within the intact ball with probability at least
$c\pi(s)^2$. Lemma~\ref{list} with $d=s$ gives fresh hit probability
at least $c'\pi(s)$. Using \eqref{feng} proves \eqref{har}.
\end{proof}

\begin{lemma}[Initial lower bound]\label{initband}
Under the hypotheses of Proposition~\ref{search}, put
\[
 U_q=\{v:(q-\tfrac12)n\le |v|\le(q+\tfrac32)n\}.
\]
Then for all large $n$,
\begin{equation}\label{band}
               \inf_{y\in U_q}\PP(y\con A)\ge u\pi(n)
\end{equation}
with $u>0$ depending only on $b$ and the critical estimates.
\end{lemma}
\begin{proof}
Put $s=\lfloor n/(100M)\rfloor$. Cover $S_{(q+1)n}$ by a bounded
number of $B_{3s}(z)$ with centres on it. By \eqref{initial} some ball has $Q\ge c b$.
By \eqref{har} its centre has hit probability at least $c'\,b\pi(n)$.
Chain \eqref{har} in steps of length at most $s$ within $U_q$.
A bounded number of steps suffices. From any point of $U_q$ one
can reach $S_{(q+1)n}$ within the band in $O(n)$ lattice steps by
increasing a maximal coordinate in absolute value or by decreasing
the absolute values of the coordinates exceeding $(q+1)n$. On the
sphere one can join any two points along its faces in $O(n)$ steps.
Take every $s$th vertex of the resulting path and its endpoint.
Every comparison ball lies in $D_q$.
\end{proof}

\section{Proof of the uniform search estimate}\label{estimates}

\subsection{The cost of deleting a cluster}

Fix a graph and a rule as in Section~\ref{algorithm}. Write $\xi$
for the probability of success, including any early declaration.
The history records the choices and test results as they occur.
At any stopping time the random labels on untested edges retain
their independent original laws conditional on this history.
Indeed, after fixing the independent randomization of the rule,
the next edge to be tested is determined by the past. Induction
over the finite sequence of tests proves the assertion for every
stopped history.

Let $V$ be the set of
all discovered lattice vertices, including those of a trial in progress.
For any lattice site $y$ define
\[
 h_V(y)=\PP^{G\setminus V}(y\con A),\qquad h_V(y)=0\ \text{if }y\in V .
\]
All edges in this induced graph are untested, so $h_V(y)$ is exactly
the conditional connection probability in that graph. It can only
decrease as $V$ grows. Denote by $\hist_i$ the history after the
choice of $o_i$ but just before its discovery. Set $h_i=h_V(o_i)$
at that time. Given $\hist_i$, this is the probability that trial
$i$ hits $A$. The hit events for different
trials are disjoint, so
\begin{equation}\label{budget}
                       \EE\sum_i h_i\le \xi .
\end{equation}
During trial $i$ let $B$ denote the conditional probability, given
the current history, that the trial hits $A$ when run to completion.
It is a bounded martingale starting from $h_i$. It accounts for
connections through vertices already discovered
in this trial. All auxiliary stopping rules below observe this
martingale without changing the underlying search.

\begin{lemma}[Loss during a trial]\label{loss}
Consider two ordered stopping times within one trial, allowing its
start just before seed discovery. Let $m$ be a
nonnegative integer. Suppose that, almost surely under the conditional
law given the first history, every lattice site newly discovered after
the first time and up to and including the second is at distance at
least $m$ from $y$.
Assume the initial $B_m(y)$ lies in the intact region, or take $m=0$
with no restriction. If $V_0,V_1$ are the two discovered sets, then
\begin{equation}\label{expectedloss}
 \EE[h_{V_0}(y)-h_{V_1}(y)\mid\text{first history}]
                       \le \pi(m)B_{\rm first}.
\end{equation}
At a single discovery the actual decrement is at most
$\pi(m) B_{\rm after}$, where $B_{\rm after}$ is
evaluated immediately upon that discovery, before any further tests.
\end{lemma}
\begin{proof}
Use the same completion of the untested labels at both times.
At either time the induced graph on the undiscovered vertices and
target leaves still has its product law. Thus the expected decrement
equals the conditional probability of the event
\[
   \{y\con A\text{ in }G\setminus V_0\}
       \setminus\{y\con A\text{ in }G\setminus V_1\}.
\]
This follows by applying conditional expectation first at the second
stopping time, then at the first.

On this event, take a simple old open path from $y$ to a target
and let $w$ be the first vertex on it belonging to $V_1\setminus V_0$.
The prefix to $w$ supplies an $m$-arm from $y$. The discovery path
of this trial from its seed to $w$, followed by the old suffix,
witnesses a hit by the full trial. These witnesses are edge-disjoint.
Indeed, all vertices of the discovery path are discovered by the
second time, whereas the prefix before $w$ has none of them.
The discovery path and suffix may overlap each other, since together
they form one witness. The old path itself is simple. Any already tested edges of the
discovery path are fixed in the first history. On the remaining
independent edges BK gives \eqref{expectedloss}. Here the arm event is taken
in $G\setminus V_0$ and its probability is at most $\pi(m)$.
The other event is ordinary seed-to-target connectivity in the
graph at the start of the trial, with tested states fixed. Its probability is $B_{\rm first}$,
regardless of how the future tests will be ordered.

For the pointwise assertion compare the states on
either side of the single step discovering $w$ (possibly the seed).
In the product graph before its removal, split a lost path at $w$.
BK bounds the loss by $\pi(m)$ times the probability that $w$
connects to $A$ in that graph. The edge by which $w$ was discovered,
if any, comes from an already removed vertex. All edges from $w$ to
the remaining graph are still untested at discovery. The suffix
probability is therefore at most $B_{\rm after}$. At a seed discovery
it is $h_i$. The argument includes $y=w$ when $m=0$.
\end{proof}

\subsection{Averaging over a random radius}

Put $\theta=1-a>0$ and fix an integer $K\ge100$ so large that
$K^{-\theta/4}\le\eta/2$ with $\eta$ from Lemma~\ref{harnack}.
Let $P=\pi(n)$. Independently of the whole search choose $r$
uniformly from the integers in $[qn,(q+1)n]$. We add $r$ to the filtration used for the proof, keeping the
rule independent of $r$. Follow the original search up to success
or completion of the first trial reaching $S_r$, whichever comes
first. Failure of the original search entails reaching $S_r$.
Write
\[
 d_j=n K^{-j},\qquad H_j=uP K^{-j\theta/4},\qquad
 t_j=\lambda K^{-j(1-\theta/2)},\qquad 0\le j\le J .
\]
Here $u$ is from \eqref{band} and $\lambda>0$ will be chosen small.
All $d_j$ are multiples of $1000$ and $d_J=1000$.
The exponent of $t_j$ satisfies $a<1-\theta/2<1$. We use the
upper inequality to control the sum of the trial probabilities and
the lower one to control the loss on deletion.

Classify the trials in this prefix by the gap $r-k_i$. Stage 0 has
gap at least $n$, stage $j$ for $0<j<J$ has gap in $[d_j,Kd_j)$,
and stage $J$ has gap in $[1,Kd_J)$. Stages occur in nondecreasing
order. Write
\[
 L_j=\{y:\big||y|-r\big|\le d_j/2\}\quad(j<J),\qquad L_J=S_r .
\]
At stage entry we seek to maintain $h_V\ge H_j$ throughout $L_j$.
The initial bound holds by Lemma~\ref{initband} since $L_0\subseteq U_q$.

For each original trial, after fixing the whole search, at most
$C_K d_j$ choices of $r$ put it in stage $j$ of the prefix. This uses
only the gap intervals, with $n+1$ choices at stage zero. For fixed
$r$, membership in a stage of the prefix is known just before the
trial begins. Consequently \eqref{budget} gives
\begin{equation}\label{avg}
 \EE\sum_{i\text{ in stage }j} h_i
              \le C_K K^{-j}\xi .
\end{equation}
Here and below the expectation includes $r$ unless it is fixed.
Constants may depend on $K$.

\paragraph{Controlling the trial probabilities.}
Let $E_1$ be the event that in some stage $j$ either the sum of
starting probabilities exceeds $t_j$, or some trial martingale in
the stage exceeds $t_j$. For a trial in stage $j$, stop $B$ on its first
exceedance of $t_j$ or at trial completion. The stopped value has
conditional mean $h_i$ given $\hist_i$ and $r$, by summing the
conditional mean-zero increments up to this bounded stopping time.
Thus the conditional probability of an exceedance is at most
$h_i/t_j$. Apply Markov's inequality to the sum of starting
probabilities. Summing both bounds and using \eqref{avg} gives
\begin{equation}\label{ex1}
 \PP(E_1)\le C \xi\sum_{j=0}^J K^{-j}/t_j
       =\frac{C\xi}{\lambda}\sum_{j=0}^J K^{-j\theta/2}
          \le C'\xi/\lambda .
\end{equation}

\subsection{Controlling the loss throughout a band}

\paragraph{Test points.}
Fix $r$. For each stage $j<J$ take nets of $L_j$ and $L_{j+1}$
with centres in the respective sets and covering radius
$s_j=\lfloor d_j/(100M)\rfloor$ in the maximum norm.
If $s_j=0$ take every point. A maximal collection with mutual
distances greater than $s_j$ gives at most $C K^{3j}$ points in
each net, by packing in $B_{18n}$ and $s_j+1\ge d_j/(100M)$.
Track decreases of $h_V$ at these points from stage entry to the
end of the stage, with the following earlier cutoffs if reached.
\begin{itemize}
\item For $L_j$ stop on the first discovery of radius at least
$r-3d_j/4$.
\item For $L_{j+1}$ stop on the first discovery of radius at least
$r-d_j/4$.
\end{itemize}
At stage $J$ track all of $S_r$ to first arrival there or the end
of the stage. This uses at most $C K^{3J}$ points. Empty stages
require no tests.

For $j<J$, up to and including each cutoff, discoveries stay at
distance at least $m_j=d_j/10$ from the respective test points.
Indeed the maximal radius increases by at most one per discovery,
and $L_{j+1}$ has half-width at most $d_j/(2K)$. The balls for
Lemma~\ref{loss} are in $D_q$. Use $m_J=0$. By \eqref{ratio},
including the fixed terminal scale,
\begin{equation}\label{rates}
 p_j:=\pi(m_j)\le C P K^{ja},\qquad
 p_j t_j\le C\lambda P K^{-j\theta/2}.
\end{equation}

\paragraph{An exponential bound for the loss.}
Let $E_2$ mean that $E_1$ does not occur but a test point loses
more than $H_j/2$ during its tracking interval in some stage $j$.
We give the tail bound in detail because a first-moment union bound
over the net would be insufficient.

Fix one stage and one test point. For this estimate truncate its
tracking interval further, just before starting a trial that would
put the cumulative sum of $h_i$ above $t_j$, or just after the
first test putting a trial martingale above $t_j$. At any stopping
time of this truncated observation the conditional expected further
loss is at most $2p_jt_j$. Indeed the current trial, if in progress,
costs at most $p_j B\le p_j t_j$ by Lemma~\ref{loss}, including
the discovery causing any overshoot. If already stopped, the
remaining loss is zero. Each subsequent admitted trial costs at
most $p_jh_i$ conditionally at its start. Admission is known then,
so conditional summation and the deterministic budget bound give at
most $p_j t_j$ more. These estimates are made without conditioning on
the absence of $E_1$.

Starting at stage entry, stop repeatedly when the loss since the
last stop first reaches $4p_jt_j$. By the preceding conditional
expectation and Markov's inequality, the probability of at least
$l$ such stops is at most $2^{-l}$. On $E_1^c$ there was no
truncation due to the budgets. Each single decrement is at most
$p_jt_j$ by the pointwise part of Lemma~\ref{loss}, so increments
between successive stops, including overshoots, are at most
$5p_jt_j$. A loss greater than $H_j/2$ on $E_1^c$ therefore needs
at least $\lfloor H_j/(10p_jt_j)\rfloor$ stops. This applies
conditionally at entry for almost every entry history.
Summing over nets and stages using \eqref{rates} gives
\begin{equation}\label{ex2}
 \PP(E_2)\le C\sum_{j\ge0} K^{3j}
               \exp\{-c(u/\lambda)K^{j\theta/4}\}.
\end{equation}
The right side tends to zero as $\lambda\downarrow0$, uniformly
in $n$ and the strategy.

\subsection{Crossing the remaining gap}

\paragraph{Comparing a long advance to a target hit.}
Call the start of a trial in stage $j$ good if
$h_V\ge \eta H_j/2$ everywhere in $L_j$ immediately before
discovering its seed. For $j<J$, a jump means discovering a site
of radius at least $r-d_j/4$ during the trial. At $J$ a jump means
reaching $S_r$. Let $E_3$ be a jump from any good start.

At a good start in stage $j<J$, let $D$ be the remaining sites of
$S_{r-d_j/4}$. The seed has radius at most $r-d_j+1$. Every
simple path from it to $D$ traverses the radial interval from
$r-d_j/2$ to $r-d_j/4$ inside $L_j$, taking the last visit to
the lower radius. Target leaves cannot be internal to this path.
The segment has at least $d_j/4$ points with consecutive distinct
values of one coordinate. In the remaining graph, the probability
that such a fixed list reaches $A$ is at least
\[
                 c H_j/\pi(d_j)
\]
by Lemma~\ref{list}, since even the $d_j/3$ neighbourhoods of the
points lie in the original intact region and deletions only remove
vertices. By \eqref{feng} the same lower bound, up to a constant,
holds for hitting $A$ from the seed conditional on connection to
$D$. If connection to $D$ is impossible there is no jump. Otherwise
a jump requires that connection, so
\begin{equation}\label{jump}
 \PP(\text{jump in trial }i\mid\hist_i,r)
 \le C h_i\,\pi(d_j)/H_j
 \le (C/u) h_i K^{j(a+\theta/4)} .
\end{equation}
The comparison uses the complete cluster even when an actual
search would stop at its first target hit. At $J$, use the endpoint
on $S_r$ alone in \eqref{feng}, giving the upper bound $C h_i/H_J$.
If the seed itself lies on $S_r$, use $h_i\ge\eta H_J/2$ directly.
Since $d_J=1000$ is fixed this also gives the last inequality of
\eqref{jump}, after changing $C$. Goodness is known at the start.
Thus \eqref{avg} gives
\begin{equation}\label{ex3}
 \PP(E_3)\le(C/u)\xi\sum_{j\ge0} K^{-3j\theta/4}
                  \le C'\xi/u .
\end{equation}

\subsection{Propagation of the lower bound}

\begin{proof}[Proof of Proposition~\ref{search}]
Suppose all three exceptions are absent and the search fails.
At entry to stage zero the required lower bound holds. Suppose it
holds at entry to stage $j<J$. Every trial start in that stage
precedes the first cutoff for the $L_j$ net, since a discovery
at that cutoff reduces the gap below $d_j$ permanently. At every
such start the net values are still at least $H_j/2$. The balls
of radius $Ms_j$ around the net points are intact, since earlier
discoveries have radii at most $r-d_j$ at a trial start.
By \eqref{har}, or direct testing for $s_j=0$, all starts are good.
Thus no jump occurs.

On leaving the stage, the gap is below $d_j$ and greater than
$d_j/4$, so the next stage cannot have been skipped. Since there
was no jump, the second net is still tracked at the end of the
stage. Its points started in $L_j$, their values are at least
$H_j/2$, and their comparison balls are intact since
$d_j/4-d_j/(2K)>Ms_j$. Thus throughout $L_{j+1}$ we have
$h_V\ge \eta H_j/2\ge H_{j+1}$ at entry. This proves the induction.
At stage $J$ the direct tests on $S_r$ keep every start good until
the first arrival there. Failure requires that arrival, hence a
jump, a contradiction.

Choose $\lambda$ so that \eqref{ex2} is less than $1/2$.
By \eqref{ex1} and \eqref{ex3},
\[
                 1\le \xi+C\xi/\lambda+1/2+C'\xi/u .
\]
The constants $u>0$ and $\lambda>0$ depend only on $b$ and the
percolation estimates. Rearranging gives $\xi\ge\delta(b)>0$,
as claimed.
\end{proof}

\section*{Acknowledgements}

\paragraph{Funding.}
The National Natural Science Foundation of China supported Tianyi Bai
(Grant Nos.~12595284, 12595280, and 12501195) and Yuval Peres
(Grant No.~W2531011).

\paragraph{Use of artificial intelligence.}
Generative AI tools were used to develop and check mathematical
arguments and to draft and revise the manuscript.

\paragraph{Lean formalization.}
The paper is formalized in Lean~4 with Mathlib \cite{github}, including
the critical percolation inputs quoted from the literature.


\begin{thebibliography}{99}
\bibitem{abnw}
M. Aizenman, A. Burchard, C. M. Newman and D. B. Wilson.
\href{https://arxiv.org/abs/math/9809145}{Scaling limits for minimal and random spanning trees in two dimensions}.
\emph{Random Structures Algorithms} \textbf{15} (1999), 319--367.

\bibitem{alex}
K. S. Alexander.
\href{https://www.jstor.org/stable/2244781}{Percolation and minimal spanning forests in infinite graphs}.
\emph{Ann. Probab.} \textbf{23} (1995), 87--104.

\bibitem{am}
K. S. Alexander and S. A. Molchanov.
\href{https://doi.org/10.1007/BF02179453}{Percolation of level sets for two-dimensional random fields with lattice symmetry}.
\emph{J. Statist. Phys.} \textbf{77} (1994), 627--643.

\bibitem{aghs}
O. Angel, J. Goodman, F. den Hollander and G. Slade.
\href{https://doi.org/10.1214/07-AOP346}{Invasion percolation on regular trees}.
\emph{Ann. Probab.} \textbf{36} (2008), 420--466.

\bibitem{bgp}
T. Bai, C. Gu and Y. Peres.
\emph{The minimal spanning forest is disconnected in high dimensions}.
\href{https://arxiv.org/abs/2612.09960v3}{arXiv:2612.09960v3} (2026).

\bibitem{tp}
T. Bai and Y. Peres.
\emph{The two-point function for nearest-neighbor bond percolation in dimensions $d\ge7$}.
\href{https://hexagonmath.org/2612.11418v2}{hexagon:2612.11418v2} (2026).

\bibitem{bk}
J. van den Berg and H. Kesten.
\href{https://doi.org/10.2307/3213860}{Inequalities with applications to percolation and reliability}.
\emph{J. Appl. Probab.} \textbf{22} (1985), 556--569.

\bibitem{br}
A. Blanc-Renaudie.
\emph{Notes on Kozma and Nitzan's proof of $\theta(p_c)=0$}.
\href{https://arxiv.org/abs/2610.10502}{arXiv:2610.10502} (2026).

\bibitem{bd}
B. Bock and M. Damron.
\href{https://doi.org/10.30757/ALEA.v22-18}{The acceptance profile of invasion percolation at $p_c$ in two dimensions}.
\emph{ALEA Lat. Am. J. Probab. Math. Stat.} \textbf{22} (2025), 493--516.

\bibitem{ccn}
J. T. Chayes, L. Chayes and C. M. Newman.
\href{https://doi.org/10.1007/BF01216096}{The stochastic geometry of invasion percolation}.
\emph{Comm. Math. Phys.} \textbf{101} (1985), 383--407.

\bibitem{dcp}
H. Duminil-Copin and R. Panis.
\href{https://doi.org/10.1007/s00440-025-01416-2}{An alternative approach for the mean-field behaviour of spread-out Bernoulli percolation in dimensions $d>6$}.
\emph{Probab. Theory Related Fields} \textbf{195} (2026), 585--657.

\bibitem{dst}
H. Duminil-Copin, V. Sidoravicius and V. Tassion.
\href{https://doi.org/10.1002/cpa.21641}{Absence of infinite cluster for critical Bernoulli percolation on slabs}.
\emph{Comm. Pure Appl. Math.} \textbf{69} (2016), 1397--1411.

\bibitem{feng}
Y. Feng.
\emph{Polynomial decay of the one-arm probability for critical
percolation in dimensions three and higher}.
\href{https://arxiv.org/abs/2612.24674v2}{arXiv:2612.24674v2} (2026).

\bibitem{fh}
R. Fitzner and R. van der Hofstad.
\href{https://doi.org/10.1214/17-EJP56}{Mean-field behavior for nearest-neighbor percolation in $d>10$}.
\emph{Electron. J. Probab.} \textbf{22} (2017), paper no.~43, 1--65.

\bibitem{gps}
C. Garban, G. Pete and O. Schramm.
\href{https://doi.org/10.1214/17-AOP1252}{The scaling limits of the minimal spanning tree and invasion percolation in the plane}.
\emph{Ann. Probab.} \textbf{46} (2018), 3501--3557.

\bibitem{github}
T. Bai and Y. Peres.
\href{https://github.com/airwall73/msf-3d-connectivity}{\emph{The minimal spanning forest on the cubic lattice is connected: Lean~4 formalization}}.
Public GitHub repository, 2027.

\bibitem{glzlow}
H. Guo, X. Li and Y. Zeng.
\emph{A pointwise lower bound for one-arm probabilities in critical Bernoulli percolation}.
\href{https://arxiv.org/abs/2612.44905}{arXiv:2612.44905} (2026).

\bibitem{glz}
H. Guo, X. Li and Y. Zeng.
\emph{Quasi-multiplicativity and scaling relations in three-dimensional
critical percolation}.
\href{https://arxiv.org/abs/2612.50439v1}{arXiv:2612.50439v1},
31 December 2026.

\bibitem{lb}
H. Guo, X. Li and Y. Zeng.
\href{https://faculty.bicmr.pku.edu.cn/~xinyili/3D_LB.pdf}{\emph{An improved one-arm
lower bound for three-dimensional critical percolation}}.
Preliminary manuscript, 31 December 2026.

\bibitem{hhs}
T. Hara, R. van der Hofstad and G. Slade.
\href{https://arxiv.org/abs/math-ph/0011046}{Critical two-point functions and the lace expansion for spread-out high-dimensional percolation and related models}.
\emph{Ann. Probab.} \textbf{31} (2003), 349--408.

\bibitem{hs}
T. Hara and G. Slade.
\href{https://doi.org/10.1007/BF02108785}{Mean-field critical behaviour for percolation in high dimensions}.
\emph{Comm. Math. Phys.} \textbf{128} (1990), 333--391.

\bibitem{hj}
R. van der Hofstad and A. A. J\'arai.
\href{https://doi.org/10.1023/B:JOSS.0000012505.39213.6a}{The incipient infinite cluster for high-dimensional unoriented percolation}.
\emph{J. Statist. Phys.} \textbf{114} (2004), 625--663.

\bibitem{jr}
T. S. Jackson and N. Read.
\href{https://doi.org/10.1103/PhysRevE.81.021130}{Theory of minimum spanning trees. I. Mean-field theory and strongly disordered spin-glass model}.
\emph{Phys. Rev. E} \textbf{81} (2010), 021130.

\bibitem{jarai}
A. A. J\'arai.
\href{https://doi.org/10.1007/s00220-003-0796-6}{Invasion percolation and the incipient infinite cluster in 2D}.
\emph{Comm. Math. Phys.} \textbf{236} (2003), 311--334.

\bibitem{kn}
G. Kozma and S. Nitzan.
\emph{A reduction of the $\theta(p_c)=0$ problem to a conjectured inequality}.
\href{https://arxiv.org/abs/2401.12397}{arXiv:2401.12397} (2024).

\bibitem{lps}
R. Lyons, Y. Peres and O. Schramm.
\href{https://arxiv.org/abs/math/0412263}{Minimal spanning forests}.
\emph{Ann. Probab.} \textbf{34} (2006), 1665--1692.

\bibitem{ns94}
C. M. Newman and D. L. Stein.
\href{https://doi.org/10.1103/PhysRevLett.72.2286}{Spin-glass model with dimension-dependent ground state multiplicity}.
\emph{Phys. Rev. Lett.} \textbf{72} (1994), 2286--2289.

\bibitem{ns}
C. M. Newman and D. L. Stein.
\href{https://doi.org/10.1007/BF02179805}{Ground-state structure in a highly disordered spin-glass model}.
\emph{J. Statist. Phys.} \textbf{82} (1996), 1113--1132.

\bibitem{ntw}
C. M. Newman, V. Tassion and W. Wu.
\href{https://doi.org/10.1002/cpa.21714}{Critical percolation and the minimal spanning tree in slabs}.
\emph{Comm. Pure Appl. Math.} \textbf{70} (2017), 2084--2120.

\bibitem{pemantle}
R. Pemantle.
\href{https://doi.org/10.1214/aop/1176990223}{Choosing a spanning tree for the integer lattice uniformly}.
\emph{Ann. Probab.} \textbf{19} (1991), 1559--1574.

\bibitem{wy}
W. Wu and S. Yang.
\emph{A new proof for $\theta(p_c)=0$}.
\href{https://arxiv.org/abs/2612.32129}{arXiv:2612.32129} (2026).
\end{thebibliography}
\end{document}